\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{microtype,booktabs,array}
\usepackage[margin=29mm,top=26mm,bottom=28mm]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{183D66}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={Rank-symmetric but nonunimodal Bruhat intervals in type A},
 pdfauthor={Yuxin Hou},
 pdfsubject={Bruhat order on symmetric groups},
 pdfkeywords={Bruhat order, rank symmetry, unimodality, Coxeter groups}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\Sym}{\mathfrak S}
\newcommand{\ee}{\mathbf e}
\newcommand{\inv}{\operatorname{inv}}
\newcommand{\len}{\ell}

\newcommand{\E}{\mathbb E}
\newcommand{\V}{\operatorname{Var}}
\newcommand{\1}[1]{\mathbf 1_{\{#1\}}}
\newcommand{\lft}{\iota_{\mathrm L}}
\newcommand{\rgt}{\iota_{\mathrm R}}
\newcommand{\rank}{\mathcal B}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\col}[2]{\binom{#1}{#2}}
\newcommand{\df}{\mathcal D}
\title{\bfseries Rank-symmetric but nonunimodal Bruhat intervals in type A}
\author{Yuxin Hou}
\date{December 17, 2026}

\begin{document}
\maketitle
\begin{abstract}
We construct an infinite family of intervals in the strong Bruhat order
on symmetric groups whose rank sequences are symmetric but not unimodal.
We use two standard parabolic subgroups that share a single simple
reflection. The rank polynomial splits into two terms related by
reflection and a remainder of exponentially smaller total mass.
The distance between the means of the two main terms grows linearly
in the parameter, whereas their standard deviations grow at most as
its square root. We prove nonunimodality by finite inequalities and
give a smaller example in $\mathfrak{S}_{25206}$ by exact integer
arithmetic.
\end{abstract}

\section{Introduction}
Let $[u,v]$ be an interval in the strong Bruhat order on a finite Weyl
group $W$. Put $d=\len(v)-\len(u)$ and write
\[
 \rank_{u,v}(t)=\sum_{u\le x\le v}t^{\len(x)-\len(u)}
             =\sum_{i=0}^{d}a_i t^i.
\]
The interval is \emph{rank-symmetric} if $a_i=a_{d-i}$ for all $i$.
It is \emph{rank-unimodal} if $a_0\le\cdots\le a_m\ge\cdots\ge a_d$
for some $m$. Equivalently, there is no \emph{valley}, that is, no
triple $i<j<h$ with $a_j<\min(a_i,a_h)$.

Brenti \cite[Conjecture~2.11]{Brenti} conjectured the stronger
inequalities $a_i^2\ge a_{i-1}a_{i+1}$ for all interior ranks.
The counterexample in \cite[Theorem~2]{Tang} uses a valley in a
sequence $(a_i q^i)$ with $q>1$. Multiplying by $q^i$ preserves
log-concavity but can change unimodality. We construct intervals for
which the rank numbers themselves have a valley.

\begin{theorem}\label{thm:main}
For every integer $K\ge1000$, put $k=70K+1$. The permutations in
Section~\ref{sec:endpoints} give an interval in $\Sym_{6k}$ of rank
$14k-7$ with a valley. Its rank polynomial is palindromic.
\end{theorem}

The proof uses only finite inequalities. The first parameter gives
$\Sym_{420006}$. For $k=4201$, an exact computation in
Section~\ref{sec:exact} gives an interval in $\Sym_{25206}$ with
\begin{equation}\label{eq:valley}
     a_{29402}> a_{29403}=a_{29404}<a_{29405}.
\end{equation}

The lower endpoint matters here. For a principal interval $[e,v]$,
Bj\"orner and Ekedahl \cite[Theorem~A]{BE} proved that
$a_i\le a_j$ for $0\le i<j\le d-i$. In particular, every
rank-symmetric principal interval in a finite Weyl group is
rank-unimodal. Our examples do not settle unimodality for general
principal intervals.

We use two copies of a parabolic subgroup, with the order reversed on
one side. The shared simple reflection prevents a large class of
permutations from pairing with its image on the other side.
The resulting two main terms have equal mass. A transfer matrix
calculation gives a difference of $3/70$ between the mean ranks
contributed by the two kinds of repeated blocks.

\section{The permutations}\label{sec:endpoints}
We use one-line notation, with $(xy)(i)=x(y(i))$ and
$\len(x)=\inv(x)$. Let $k\ge2$, $N=3k+1$,
$h=2k+1$, and $s=(N-1,N)$. The longest element of $\Sym_N$ is $w_0$.
Make two words $u_0,v_0$ of length $N$ on the ordered alphabet
$1,\ldots,k+1$, reading the following table from top to bottom. Each
parenthesized entry gives two successive letters.
\[
\begin{array}{@{}lll@{}}
\toprule
\text{indices in order}&u_0&v_0\\
\midrule
 i=k,k-1,\ldots,1 &(i,i+1)&(i+1,i+1)\\
 \text{position } h& k+1&k+1\\
 i=1,2,\ldots,k&i+1&i\\
\bottomrule
\end{array}
\]
Letter 1 represents the value 1. Each letter $i>1$ occurs three times
and represents the consecutive values $3i-4,3i-3,3i-2$.
Turn $u_0$ into $\gamma$ by assigning these values in increasing order
of occurrence. Turn $v_0$ into $\alpha$ by assigning them in decreasing
order, \emph{except} for letter $k+1$, whose values are assigned in the
order $N-1,N-2,N$. In particular, both permutations have a left ascent $s$.
For example, at $k=3$ the pair is
\[
 \gamma=(5,8,2,6,1,3,9,4,7,10),\qquad
 \alpha=(9,8,7,6,4,3,10,1,2,5).
\]

In $\Sym_{2N-2}=\Sym_{6k}$ embed $\Sym_N$ on the first $N$ positions
by $\lft$. Define $\rgt(x)$ by acting as $w_0 x w_0$ on the last $N$
positions, in their increasing order, and fixing the other positions.
Thus $\lft(s)=\rgt(s)=s_*$, the transposition of $N-1,N$ in the large group.
Set
\[
 \delta=s\alpha w_0,\qquad \beta=s\gamma w_0.
\]
The two endpoints of our interval are
\begin{equation}\label{eq:ends}
 \boxed{\quad u=\lft(\gamma^{-1})\,s_*\,\rgt(\delta),
 \qquad v=\lft(\alpha^{-1})\,\rgt(\beta).\quad}
\end{equation}
The two copies overlap in exactly two positions. All length shifts below
use this overlap.

We will prove $s\gamma\le\alpha$ and
$D:=\len(\alpha)-\len(\gamma)=7k-3$ in Section~\ref{sec:words}.
The gluing lemma in Section~\ref{sec:glue} shows that $u\le v$ and
\begin{equation}\label{eq:length}
 \len(u)=\binom N2-D,\qquad \len(v)=\binom N2+D-1.
\end{equation}
For $k=4201$ these lengths are $79\,394\,702$ and $79\,453\,509$.

\section{Gluing at a simple reflection}\label{sec:glue}
In this section we allow any $\gamma,\alpha\in\Sym_N$ with
$\gamma<s\gamma$, $\alpha<s\alpha$ and $s\gamma\le\alpha$.
We keep \eqref{eq:ends} and set $D=\len(\alpha)-\len(\gamma)$.
For $x\in\Sym_N$ call $x$ minimal if $x<s x$, that is, $N-1$ occurs
before $N$. Define $Q$ to count minimal $x\in[\gamma,\alpha]$, with weight
$t^{\len(x)-\len(\gamma)}$. Use the same weight to form its two subpolynomials
\[
 L:\ x\ge s\gamma,\qquad H:\ sx\le\alpha .
\]
Write $P=\rank_{s\gamma,\alpha}$. The two parts of this last interval
according to minimality give
\begin{equation}\label{eq:P}
              P=t^{-1}L+H .
\end{equation}
Indeed, if $x$ and $y$ are minimal, $x\le y$ iff $sx\le sy$.
For the forward implication prepend $s$ to a reduced subword. In the
other direction, $x<s x\le sy$. A reduced subword for $x$ in the
word $s\cdot y$ cannot use its initial $s$, so $x\le y$. This also shows that the
nonminimal elements in $[s\gamma,\alpha]$ are exactly the $sx$ counted
through $H$. We use the subword property \cite[Thm.~2.2.2]{BB} throughout.

Write $F^*=F(t^{-1})$. The map $x\mapsto sxw_0$ reverses order on
minimal elements and gives the corresponding polynomials for
$[\delta,\beta]$. In fact, right multiplication by $w_0$ reverses Bruhat
order and changes left ascents to descents, and removing a common left
descent preserves order. Indeed, for $\phi(x)=sxw_0$ the two extra tests read
\[
 s\delta\le\phi(x)\ \Longleftrightarrow\ sx\le\alpha,
 \qquad
 s\phi(x)\le\beta\ \Longleftrightarrow\ s\gamma\le x.
\] Consequently
\[
 Q'=t^D Q^*,\qquad L'=t^D H^*,\qquad H'=t^D L^*,\qquad
 P'=t^{D-1} P^* .
\]
For $P'$ one can also reverse the entire interval by $x\mapsto xw_0$.

\begin{lemma}\label{lem:glue}
For the endpoints \eqref{eq:ends} one has $u\le v$, the lengths in
\eqref{eq:length}, and
\begin{equation}\label{eq:glue}
 \rank_{u,v}= P Q'+Q P'-t^{-1}LL'-HH'.
\end{equation}
\end{lemma}
\begin{proof}
Write the left and right subgroups as $J$ and $K$. Put
$g=\lft(\gamma^{-1})$, $a_0=\lft(\alpha^{-1})$, $d_0=\rgt(\delta)$,
$b_0=\rgt(\beta)$. Inversion on the left converts our left ascent tests
into right ascent tests and preserves order and length.
Every element below $v=a_0b_0$ has a unique form
\[
             p\,s_*^\epsilon q,\qquad
 p\in J,\quad p<ps_*,\qquad q\in K,\quad q<s_*q,\qquad
 \epsilon\in\{0,1\}.
\]
Here and below, uniqueness refers to the three factors with these
conditions. The lengths add since the entries of $p$ on the last $N$
positions are increasing, and $q$ has a left ascent at $s_*$.
In particular concatenating reduced words for $a_0,b_0$ gives a reduced word.
Split a reduced subword at the join and remove a possible final $s_*$
from the left factor and a possible initial $s_*$ from the right factor,
using their descent tests. Both cannot be removed at once, since the
original subword was reduced. This proves existence. For uniqueness,
if $ps_*^\epsilon q=\widetilde p s_*^{\widetilde\epsilon}\widetilde q$,
then $\widetilde p^{-1}p\in J\cap K=\{1,s_*\}$. Both left factors have
a right ascent at $s_*$, so $\widetilde p=p$. The left ascent condition
on $q,\widetilde q$ now gives $\widetilde q=q$ and
$\widetilde\epsilon=\epsilon$.

For $u\le p s_*^\epsilon q\le v$ we must have
$g\le p\le a_0$ and $d_0\le q\le b_0$. In addition the exact tests are
\[
\begin{array}{ccl}
 \epsilon=0 && gs_*\le p\ \text{ or }\ s_*d_0\le q,\\
 \epsilon=1 && ps_*\le a_0\ \text{ or }\ s_*q\le b_0 .
\end{array}
\]
For the upper comparison use the split just described. When
$\epsilon=1$, the common reflection must come from the end of the
left factor or the beginning of the right factor. For the lower
comparison split a reduced subword for $u$ inside a fixed word
$p\cdot s_*^\epsilon\cdot q$. Uniqueness forces the two minimal
representatives to be $g,d_0$. Exactly one $s_*$ has to occur between
them, either taken in the middle or supplied by one of the two factors.
Conversely the displayed tests allow the required subwords to be
concatenated. In particular $gs_*\le a_0$ gives $u\le v$.
The lengths of the two products now give \eqref{eq:length}.

The case $\epsilon=0$ contributes $t^{-1}(LQ'+QL'-LL')$, since $u$
already uses one $s_*$. The other case contributes $HQ'+QH'-HH'$.
Their sum gives \eqref{eq:glue}.
\end{proof}

Substituting the reflected polynomials and using $L=t(P-H)$ gives
\begin{equation}\label{eq:almost}
 t^{-D}\rank_{u,v}
 =P(Q^*-H^*)+t^{-1}(Q-H)P^*+(1+t^{-1})HH^* .
\end{equation}
In particular the polynomial is palindromic of degree $2D-1$.

\section{Counting the permutations on one side}\label{sec:words}
For a word $x$ let $R_x(i,j)$ count letters at most $j$ in its first
$i$ places. For permutations we use the same notation with values in
place of letters. The rank criterion for strong Bruhat order is
$x\le y$ iff $R_x\ge R_y$ entrywise \cite[Thm.~2.1.5]{BB}.
Replacing each permutation value by its letter gives the constraints
\begin{equation}\label{eq:band}
             R_{v_0}\le R_x\le R_{u_0}.
\end{equation}
These include the last prefix, so they fix all multiplicities.
The difference $R_{u_0}-R_{v_0}$ is binary. On the first $2k$ rows
each pair adds one active coordinate $j$, in the order $k,k-1,\ldots,1$.
Its first row adds that coordinate and its second leaves it active.
The middle row $h$ changes nothing, and the last $k$ rows remove the
coordinates $1,\ldots,k$ in order. Thus we may record
$R_x-R_{v_0}$ on the active coordinates by a string of bits in
increasing coordinate order.

\medskip
\noindent\textbf{Lifting the letters.}
For each three-value group except the last, any internal order is allowed.
Indeed if $a,b$ are the prefix counts at the two bounding value cuts, then
the count at a cut $j$ places inside that group lies between
$\max(a,b-3+j)$ and $\min(a+j,b)$. Both bounds are increasing in $a,b$.
The lower permutation realizes the upper bound and the upper permutation
realizes the lower one. The sum over all internal orders of each such group is
$(1+t)(1+t+t^2)$, the inversion polynomial of $\Sym_3$.

For the last group write $A_0=N-2,B_0=N-1,C_0=N$ and let its positions
be $i_1<i_2<i_3$. Equation \eqref{eq:band} gives
\[
       i_1\le2,\qquad i_2\le h\le i_3 .
\]
In $\gamma$ these positions are $2,h,N$ with order $A_0 B_0 C_0$,
and in $\alpha$ they are $1,2,h$ with order $B_0 A_0 C_0$.
The remaining tests for $[\gamma,\alpha]$ say that $C_0$ occurs at or
after $h$ and that the earlier of $B_0,C_0$ is at or before $h$.
Indeed the cut $N-1$ tests $C_0$ alone. At $N-2$ the sorted positions
of $B_0,C_0$ must lie componentwise between $(1,h)$ and $(h,N)$.
This proves the stated tests. Replacing $\gamma$ by $s\gamma$ adds
the requirement that $C_0$ be exactly at $h$. In particular
$s\gamma\le\alpha$.

Write $A,B,C$ for $A_0,B_0,C_0$ in the following table. The condition
$x<s x$ puts $B$ before $C$. For $H$ we also need $B$ at or after $h$,
since $B$ becomes the largest value in $sx$. These restrictions give
all the allowed orders:
\[
\begin{array}{@{}lccc@{}}
\toprule
 & Q & P & H\\
\midrule
 i_3=h       & ABC,\ BAC       & ABC,\ BAC        & \varnothing\\
 i_2=h       & ABC,\ BAC,\ BCA & ACB,\ BCA        & ABC\\
 i_2<h<i_3   & ABC,\ BAC       & \varnothing      & \varnothing\\
\bottomrule
\end{array}
\]
Let $T$ count the last row of the $Q$ column, with the same weights
as $Q$. Equivalently, the letter at $h$ is smaller than $k+1$.
The table gives
\[
                         Q-H-T=tP.
\]
Indeed, in the first row keep both orders. In the second row remove
$ABC$ and match $BAC$ with $ACB$, leaving $BCA$ unchanged. This
preserves the number of inversions, since the three values are
consecutive and both $BAC$ and $ACB$ have one internal inversion.
The factor $t$ accounts for the change of lower endpoint from
$\gamma$ to $s\gamma$. In particular no term $TT^*$ occurs when we
substitute in \eqref{eq:almost}.

\medskip
\noindent\textbf{The weight of a word.}
Put $\df(i,j)=R_{u_0}(i,j)-R_x(i,j)$ and use strict inversions for
words. The relative inversion number has the local expression
\begin{equation}\label{eq:local}
 \inv(x)-\inv(u_0)=
 \sum_{i=1}^{N}\bigl(\df(i-1,x_i)+\df(i,(u_0)_i-1)\bigr).
\end{equation}
To see this, write $\inv(x)=\sum_i(i-1-R_x(i-1,x_i))$.
In the difference add and subtract $\sum_i R_{u_0}(i-1,x_i)$.
For a fixed earlier position $i$, the difference between the counts
of later letters at least $(u_0)_i$ in $u_0$ and in $x$ is exactly
$\df(i,(u_0)_i-1)$ by equal multiplicities. This gives the second term
in \eqref{eq:local}. In a lifted permutation, inversions
within groups add independently to this word statistic.

At $x=v_0$, the first and second rows of each pair contribute
$\1{j<k}$ and $1+\1{j<k}$. The middle contributes 1, and the bottom
rows contribute $k$ in total. This gives $4k-1$ word inversions above
$u_0$. Internal inversions add $3(k-1)+1$, proving $D=7k-3$.

\section{Two short transfer calculations}\label{sec:transfer}
Use the polynomials
\[
 a=1+t,\qquad b=1+t+t^2,\qquad c=ab-t^2,\qquad
 p=a^2+t^2b,\qquad g=ac.
\]
Let $F(x)$ count the ways to obtain the bit string $x$ at the end of
the corresponding number of top pairs, weighted by \eqref{eq:local}
on those rows. Here the variable $x$ is a bit string, and the chosen
letters are the row choices producing it. Let $r$ be the initial run
length of zeros in $x$, $x^{(\lambda)}$ the result of changing the first
$\lambda$ zeros to ones, and
\[
 A(x)=\sum_{\lambda=0}^{r}t^{\1{\lambda<r}}F(x^{(\lambda)}).
 \qquad F(\varnothing)=A(\varnothing)=1.
\]

\begin{lemma}\label{lem:top}
The top weights on nonempty strings are products of consecutive-letter
weights, followed by a final weight. The top and bottom matrices and
their final columns, in the order $0,1$, are
\[
 M_{\rm top}=\begin{pmatrix}c&t\\ ab/t&a\end{pmatrix},
 \qquad v_{\rm top}=\col{t}{a},\qquad
 M_{\rm bot}=\begin{pmatrix}t&t\\t&a\end{pmatrix},
 \qquad v_{\rm bot}=\col{t}{1}.
\]
Explicitly, for $x=x_1\cdots x_m$, $m\ge1$, the top weight is
\[
 F(x)=\left(\prod_{i=1}^{m-1}
       (M_{\rm top})_{x_i,x_{i+1}}\right)(v_{\rm top})_{x_m}.
\]
The analogous bottom product counts all completions from a given
string just after the middle row. Both products have no negative powers.
\end{lemma}

\begin{proof}
To reach $\eta x$ after the pair that adds coordinate $j$, the previous
string must be $x^{(\lambda)}$ for some $0\le\lambda\le r$.
Choosing a letter $y>j+1$ instead of $j+1$ subtracts one from coordinates
$j+1,\ldots,y-1$. They must all have been ones. Only one row of the
pair can do this, since the first such change leaves a zero at $j+1$.
Choosing $j$ adds one at the new coordinate. A smaller letter would
change an inactive coordinate. These are all possibilities. With
$e=\1{\lambda<r}$, the table gives the row choices and the sum of
their two exponents in \eqref{eq:local}.
\[
\begin{array}{@{}c c c c l@{}}
\toprule
 \eta&\text{first}&\text{second}&\text{condition}&\text{exponent}\\
\midrule
 1&j&j+1+\lambda& &e\\
 1&j+1+\lambda&j& &1+e\\
 0&j+1+\lambda&j+1& &1+\1{r>0}+e\\
 0&j+1&j+1+\lambda&\lambda>0&1+e\\
\bottomrule
\end{array}
\]
For example, a change ending at $j+1+\lambda$ sees a zero in the final
suffix there precisely if $\lambda<r$. At the end of the active range
the slack is zero. In the third row the second choice also sees the
bit at $j+1$, hence the term $\1{r>0}$.

Summing the table gives
\[
 F(1x)=a A(x),\qquad F(0x)=ta A(x)-t^2 F(x).
\]
Also $A(1x)=F(1x)$. Set $e_0=\1{r>0}$. Separating $\lambda=0,1$
from the rest in $A(0x)$ gives
\begin{align*}
 A(0x)&=tF(0x)+at^{e_0} A(x)+a(A(x)-t^{e_0}F(x))\\
      &=tF(0x)+aA(x)+at(A(x)-F(x))=(b/t)F(0x).
\end{align*}
Here $A(x)=F(x)$ when $r=0$.
This proves the two top weights at each adjacent pair, with single-bit
weights $F(0)=t$ and $F(1)=a$.

At the bottom row removing coordinate $j$, a leading zero forces letter
$j$, with weight $t$. A leading one allows changing any positive initial
segment of the run of ones to zeros, by choosing the first letter after
that segment. The removed bit disappears. For a segment of length $l$,
the $l-1$ remaining zeros then have forced weight $t^{l-1}$.
The change itself costs one inversion exactly if the segment ends
immediately before a zero. Thus a run of $b_0$ ones is partitioned into
consecutive nonempty segments. Each uncut internal gap contributes $t$,
each cut contributes 1, and the end of the run contributes $t$ if a
zero follows. This gives precisely the bottom matrix and column.
\end{proof}

\section{All possible middle rows}
Let $r=k-1$ for the remainder of the paper. Define
\[
 M=M_{\rm top}\circ M_{\rm bot}=
 \begin{pmatrix}tc&t^2\\ ab&a^2\end{pmatrix},\qquad
 \ee=(1,1),\qquad J=a(ab)^r,
\]
where $\circ$ denotes entrywise multiplication. The power $(ab)^r$
counts the internal orders of the intermediate groups. We have also
included one factor $a$ from the last group in $J$.

Recall that $T$ counts the part of $Q$ for which the letter at $h$
is smaller than $k+1$. The sum below includes every such choice.

\begin{prop}\label{prop:counts}
With $z=(t^2c,a^2 b)\tr$ one has
\begin{align}
 P &= J b p^r,\qquad
 H=J\ee M^r\col{0}{1},\qquad Q=H+tP+T, \label{eq:ph}\\
 T &=J\sum_{l=0}^r g^{r-l} C_l,\qquad
 C_0=t^2,\qquad C_l=t\ee M^{l-1}z\quad (1\le l\le r).
 \label{eq:t}
\end{align}
Consequently the rank polynomial of the ordinary interval is
\begin{equation}\label{eq:positive}
 \boxed{\quad
 \rank_{u,v}=t^D\big(PT^*+t^{-1}TP^*
                  +(1+t^{-1})(PP^*+HH^*)\big).\quad}
\end{equation}
\end{prop}
\begin{proof}
If the middle letter is $k+1$, the strings before and after it coincide.
For a last bit zero the two top occurrences of the highest group
have already appeared, so $i_3=h$. For a last bit one we have $i_2=h$.
The last bit is $x_k$, and the middle row contributes $1-x_k$ to
\eqref{eq:local}. Combine this with the internal orders found above.
For $P$ the internal weights are $a,ta$, respectively, and we subtract
one rank because the base is $s\gamma$. The two weights, including
the middle row and the shift, are therefore both $a$.
For $Q-T$ the two weights are $ta,b$ and for $H$ they are $0,1$.
Multiplying by the final weights of the two strings and extracting $J$,
we obtain
\[
 \frac P J=\ee M^r\col{t^2}{a},\quad
 \frac{Q-T}J=\ee M^r\col{t^3}{b},\quad
 \frac H J=\ee M^r\col{0}{1}.
\]
As $M(t^2,a)\tr=p(t^2,a)\tr$ and $b-1=ta$, these give \eqref{eq:ph}.

If the middle letter is $l+1\le k$, it adds one to exactly the last
$k-l$ active coordinates. Thus the strings have the form
\[
     x\,0^{\,k-l}\quad\longrightarrow\quad x\,1^{\,k-l},
     \qquad |x|=l .
\]
Conversely every such gluing of the two strings is valid by
\eqref{eq:band}. The prefix counts join exactly and the last prefix
fixes every letter total. The middle contributes one inversion,
and the last group has internal weight $a$ for $Q$.
Each pair inside the changed suffix contributes $ca=g$, and the
last position contributes $t$. If $l=0$, this gives $J t^2 g^r$.
If $l>0$, the transition from the last bit of $x$ into the suffix has
weights $tc,a^2b/t$ by Lemma~\ref{lem:top}. Multiplying by the final
$t$ gives $z$. This proves \eqref{eq:t}. Substituting $Q-H=tP+T$
in \eqref{eq:almost} proves \eqref{eq:positive}.
\end{proof}

\section{A strict valley by finite inequalities}\label{sec:bounds}
For a nonzero polynomial $f$ with nonnegative coefficients, let $X_f$
have mass $[t^i]f/f(1)$ at $i$. A product corresponds to a sum of
independent variables. In particular $PT^*$ has normalized exponent
$X_P-X_T$, where the two variables are independent. We use $t=1$ only
to normalize these distributions.

First bound the error in \eqref{eq:positive}. Since $H$ is coefficientwise
bounded by $P$ from \eqref{eq:P} and $T(1)\ge J(1)10^r$,
\begin{equation}\label{eq:mass}
 \frac{2(P(1)^2+H(1)^2)}{P(1)T(1)}
       \le 4\frac{P(1)}{T(1)}\le12(7/10)^r .
\end{equation}
For the main terms, the difference of two small means will be decisive.
The moments obtained by differentiating the displayed polynomials are
\[
\begin{array}{c@{\qquad}ccccc}
 \toprule
 f & a & b & ab & p & g\\
 \midrule
 f(1)&2&3&6&7&10\\
 \E X_f&1/2&1&3/2&13/7&19/10\\
 \V X_f&1/4&2/3&11/12&76/49&129/100\\
 \bottomrule
\end{array}
\]
In particular $\E X_g-\E X_p=3/70$.

Choose the summand of $T$ in \eqref{eq:t} by setting
\[
 \Pr(\Lambda=l)=J(1)10^{r-l} C_l(1)/T(1)
 \qquad (0\le l\le r).
\]
The vector $(1,2)\tr$ is a right
eigenvector of $M(1)$ with eigenvalue 7, and $z(1)=(5,12)\tr\le
6(1,2)\tr$. Thus for $l\ge1$,
\[
 \Pr(\Lambda=l)\le\frac{C_l(1)}{10^l}
 \le \frac{18\cdot7^{l-1}}{10^l}\le 3(7/10)^l.
\]
The final bound also holds for $l=0$. Since $\deg C_l\le4l+2$,
every exponent $x$ of $C_l$ satisfies
\[
       |x-(2+19l/10)|\le 3(l+1).
\]
Given $\Lambda=l$, draw $x$ according to $X_{C_l}$. Conditionally on
$l,x$, the remaining part of $X_T$ has the law of $X_J$ plus $r-l$
independent copies of $X_g$. In $X_P$ the copy of $X_J$ is independent
of the one in $X_T$. Thus $Y=X_P-X_T+1+3r/70$ has conditional mean
$2+19l/10-x$ and conditional variance
\[
   2\V X_J+\V X_b+r\V X_p+(r-l)\V X_g.
\]
Adding the squared conditional mean and averaging gives
\begin{align}
 &\E\bigl[(X_P-X_T+1+3r/70)^2\bigr]\notag\\
 &\quad\le
 2\left(\frac14+\frac{11r}{12}\right)+\frac23
 +\left(\frac{76}{49}+\frac{129}{100}\right)r
 +27\sum_{l\ge0}(l+1)^2(7/10)^l < 5k .
 \label{eq:moment}
\end{align}
Here $r=70K\ge70000$. Indeed the series before the factor 27 equals
$(1+7/10)/(1-7/10)^3$, so the last term is 1700. The factor 27
comes from bounding $\Pr(\Lambda=l)$ by $3(7/10)^l$ and the
squared conditional mean by $9(l+1)^2$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $Z=P(1)T(1)$. Each of the first two terms of \eqref{eq:positive},
including its shift, has mass $Z$. The centers in \eqref{eq:moment}
after the shifts are $D-1-3K$ and $D+3K$, respectively.
Consider the closed integer windows
\[
\begin{array}{ll}
 I_-=[D-1-4K,D-1-2K],& I_0=[D-K,D+K-1],\\
 I_+=[D+2K,D+4K].&
\end{array}
\]
They are disjoint and in range. A main term outside its own outer
window is at distance greater than $K$ from its center. Every point of
$I_0$ is at distance at least $2K+1$ from either center.
By \eqref{eq:mass}, \eqref{eq:moment}, and the second moment inequality,
\begin{align*}
 Z^{-1}\sum_{i\in I_\pm}a_i
       &\ge 1-\frac{5k}{K^2}>\frac{64}{100},\\
 Z^{-1}\sum_{i\in I_0}a_i
       &\le \frac{10k}{(2K+1)^2}+12(7/10)^r<\frac{18}{100}.
\end{align*}
For the last bound use $(7/10)^{30}<1/40000$.
The outer windows have $2K+1$ ranks and the middle one has $2K$.
Thus the average in each outer window exceeds the middle average.
Choosing a coefficient at least as large as the respective average in
each outer window and one at most the average in the middle proves a
strict valley.
\end{proof}

\section{A smaller example with specified ranks}\label{sec:exact}
This section is independent of the estimates in Section~\ref{sec:bounds}.
It gives a second, computational certificate using the same exact counting
formulas. We specify the integer algorithm so that the comparison can be
checked without listing the elements of the interval.

Set $k=4201$, $r=4200$, $D=29404$. To evaluate \eqref{eq:ph}--\eqref{eq:t}
put $f=ta$, $b_5=p-f=1+t+t^2+t^3+t^4$ and
\[
 z_0=t^2c+a^2b,\qquad z_1=b^2(t^2c+a^2),\qquad
 A_x=Jx^r \quad (x=p,f,g).
\]
The rank-one identity
\[
    M=fI+\col{t^2}{a}(b,1)
\]
implies $M^i=f^i I+(p^i-f^i)(M-fI)/b_5$.
Writing $X=(A_g-A_f)/(g-f)$ and $Y=(A_g-A_p)/(g-p)$, we obtain
\begin{equation}\label{eq:fast}
 \begin{aligned}
 P&=bA_p,\\
 H&=A_f+b(A_p-A_f)/b_5,\\
 T&=t^2 A_g+t\big(z_0X+z_1(Y-X)/b_5\big).
 \end{aligned}
\end{equation}
Indeed $\ee z=z_0$, $\ee(M-fI)z=z_1$, and the sums of the two geometric
progressions are $X$ and $Y$. All divisions here are exact in
$\mathbb Z[t]$. In particular $p\equiv f\bmod b_5$ gives $Y\equiv X\bmod b_5$
by the finite geometric-sum expression.

For each $A_x=a(abx)^r$ remove the initial power of $t$ from the base.
For the remaining base $w$ with constant coefficient 1, the
coefficients of $w^r$ are determined by $y_0=1$ and
\[
  i y_i=\sum_{j=1}^{\min(i,\deg w)}
    ((r+1)j-i) w_j y_{i-j}.
\]
This follows by differentiating. Restore the removed power and perform
\eqref{eq:fast}. Finally let $[A,B]_j=\sum_i A_{i+j}B_i$, extending
coefficients by zero. Extraction from \eqref{eq:positive} gives
\begin{equation}\label{eq:dot}
 a_{D+j}=[P,T]_j+[T,P]_{j+1}
       +\sum_{X\in\{P,H\}}\big([X,X]_j+[X,X]_{j+1}\big).
\end{equation}

\noindent
Evaluating \eqref{eq:dot} with integer arithmetic gives the following
table. Each rank number in the middle column has 14,286 decimal digits
in full.
\[
\begin{array}{@{}rlr@{}}
 \toprule
 D+j & \text{first 18 digits of }a_{D+j} &
       \lfloor 10^9 a_{D+j}/a_D\rfloor\\
 \midrule
 29404 &148450210979088850&1000000000\\
 29405 &148455121944247131&1000033081\\
 29584 &175535793903433568&1182455671\\
 \bottomrule
\end{array}
\]
By palindromicity this proves \eqref{eq:valley}. In fact,
$\lfloor 10^9 a_{29405}/a_{29404}\rfloor=1\,000\,033\,081$
already implies the required strict inequality.

\medskip
\noindent\textbf{A second coefficient extraction.}
One can instead expand the products in \eqref{eq:positive} before
extracting coefficients. Put
$o=1+t^2$, $C=o b_5$, and $\psi=1+2t+4t^2+3t^3+2t^4+t^5$.
Clearing the denominators in \eqref{eq:fast} gives
\begin{align*}
 CP/J&=C b p^r,\\
 CH/J&=o\,(b p^r+t^3 a f^r),\\
 CT/J&=\psi b_5 g^r-o b(1+tb+tb_5)p^r-t^6 f^r.
\end{align*}
For example, the last line follows using $g-p=tb$, $g-f=a^2o$,
$z_1-b_5z_0=-t^5a^2$ and $t^2c+a^2=1+tb+tb_5$.
In $t\rank_{u,v}$, reverse the starred numerators at degree $4r+9$,
padding with zeros. This absorbs the monomial shift since
$D-(3r+1)+6-(4r+9)=0$.
The terms left after the small factors are extracted have the form
$A^r/C^2$ with $A=(ab)^2 x\, t^4 y(t^{-1})$ for $x,y\in\{p,f,g\}$.
After removing any initial power of $t$ from $A$ to leave $A_0$,
the series $Z=A_0^r/C^2$ has constant term 1 and satisfies
\[
   A_0 C Z'=(r A_0' C-2 A_0 C') Z .
\]
This gives an integer coefficient recursion with bounded memory in
the number of stored coefficients. The two implementations give
identical integers in all three positions.

As a check on the counting formulas at $k=3$, one can work directly
with the endpoints in $\Sym_{18}$. At step $i$, keep each set $S$ of
$i$ prefix values whose increasing rearrangement lies componentwise
between those for the first $i$ values of $u$ and $v$. Starting from
the empty set with weight $1$, append $y\notin S$ whenever the new
set passes the next test, and multiply the weight by
$t^{|\{x\in S:x>y\}|}$. Sum the contributions to each set.
The final polynomial, divided by $t^{\len(u)}$, agrees with
\eqref{eq:positive} in all 36 ranks, giving $820\,782\,720$ elements.

\section*{Use of artificial intelligence}
OpenAI Codex developed the construction and proofs, wrote the initial
manuscript, and generated the code for the integer computations. ChatGPT
was used to check the arguments, independently recompute the key
coefficient inequalities, and revise the manuscript.

\end{document}